\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\allowdisplaybreaks[1]
\date{}
\title[Nonreal zeros of a divisor interpolation series]{A transition law for nonreal zeros of a divisor interpolation series}
\hypersetup{pdftitle={A transition law for nonreal zeros of a divisor interpolation series},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the fourteenth paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
We interpolate the sum of two shifted divisor counts by a series of
squared sinc functions. In a shrinking strip over a dyadic interval,
the proportion of unit cells containing a nonreal conjugate pair has
a transition profile equal to the square of the standard normal
distribution function. At the critical height the proportion tends
to one quarter. We also give an explicit height up to which all zeros
in the strip are real. The proof locates the zeros in each cell and estimates
a distance-weighted sum of neighboring divisor counts. For weights
of exponent $a>1$ this sum has logarithm
$a(2^{1/a}-1)\log\log X+O_{\mathbb P}(1)$. A second moment estimate
keeps track of prime divisors shared by different neighbors.
\end{abstract}
\maketitle
\newcommand{\Prob}{\mathbb P}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\Normal}{\mathcal G}
\newcommand{\cells}{\mathcal I_X}
\newcommand{\op}{O_{\Prob}}
\section{The transition in a thin strip}
Let $\tau(n)$ denote the number of positive divisors of $n$.
For integer $n$ define
\[
 \beta(n)=
 \begin{cases}\tau(|n|)-2&(|n|\ge2),\\0&(|n|\le1),\end{cases}
 \qquad S_n=\beta(n-1)+\beta(n+1).
\]
Our interpolation and its centered version are
\begin{equation}\label{interp}
 A(z)=\sum_{n\in\Z} S_n\,\sinc^2(z-n),\qquad
 \Phi(z)=A(z)-\tfrac12,\qquad
 \sinc z=\frac{\sin\pi z}{\pi z},
\end{equation}
with $\sinc 0=1$. The series converges normally on compact sets
by $\tau(n)\le2\sqrt n$. In particular $A$ is entire and $A(m)=S_m$.
At each integer $m\ge12$, $\Phi(m)<0$ precisely when $m-1$ and
$m+1$ are prime.

Take $X$ a positive integer tending to infinity. Write
$\cells=[X,2X]\cap\Z$, $L=\log X$, $\ell=\log L$. For $y>0$
let $B_X(y)$ be the number of cells $|\re z-m|<1/2$, $m\in\cells$,
containing a zero of $\Phi$ with $0<\im z<y$. Put
\[
 \gamma=\sqrt2-1-\tfrac12\log 2,\qquad
 \Normal(s)=\frac1{\sqrt{2\pi}}\int_{-\infty}^s \e^{-v^2/2}\,\dd v .
\]
\begin{theorem}\label{transition}
For each fixed real $s$, set
$y_X(s)=L^{-\gamma}\exp((s\log2)\sqrt\ell/2)$. Then
\begin{equation}\label{profile}
 \lim_{X\to\infty}\frac{B_X(y_X(s))}{X+1}=\Normal(s)^2 .
\end{equation}
The limit at $y=L^{-\gamma}$ is $1/4$. At $y=L^{-\alpha}$,
$\alpha>0$, it is one for $\alpha<\gamma$ and zero for
$\alpha>\gamma$.
\end{theorem}

For $0<y\le10^{-4}$, $X\ge12$, let $N_X(y)$ be half the number
of zeros, counted with multiplicity, in
\[
 X-\tfrac12<\re z<2X+\tfrac12,\qquad |\im z|<y.
\]
We prove the exact identity
\begin{equation}\label{identity}
 N_X(y)=\#\{m\in\cells:S_m=0\}+B_X(y).
\end{equation}
Thus \eqref{profile} also describes the excess from counting all
zeros in the strip. The normalization counts cells out of the
whole interval. The theorem gives no lower bound for the number
of prime pairs. Corollary~\ref{safe} gives a range of heights with
no excess at all. Corollary~\ref{quantiles} gives the height at any
fixed limiting proportion.

\subsection{The arithmetic input}
For $a>1$ put
\[
 H_a(m)=\sum_{k\in\Z\setminus\{0\}}\frac{S_{m+k}}{|k|^a},
 \qquad \lambda=2^{1/a},\quad \kappa_a=a(\lambda-1).
\]
These sums converge by the elementary bound
$\tau(n)\ll_\eps n^\eps$ for every $\eps>0$.
Indeed $b+1\le p^{\eps b}$ for all $b\ge1$ when $p^\eps\ge2$,
and finitely many smaller primes contribute a bounded factor.
All probabilities below use the uniform measure on $\cells$
unless a separate model is specified.

\begin{theorem}\label{weighted}
For each fixed $a>1$ we have
\begin{equation}\label{weight}
 \log H_a(m)=\kappa_a\ell+\op(1).
\end{equation}
Here $\op(1)$ means bounded in probability. Moreover, for all
fixed $u\ge1$,
\[
 c_a u^{-1/a}\le
 \liminf_{X\to\infty}\Prob\{H_a(m)>u L^{\kappa_a}\}
 \le\limsup_{X\to\infty}\Prob\{H_a(m)>u L^{\kappa_a}\}
 \le C_a u^{-1/a}
\]
with positive constants depending only on $a$.
\end{theorem}

The exponent in \eqref{weight} depends on the large values of
the divisor function among many nearby integers. The local zero
equation involves $H_2(m)$ and the two values $\tau(m\pm1)$.
The classical Erd\H os--Kac theorem \cite{EK} and its multivariate
extensions, including \cite{Man,ELS}, provide the background for
the latter pair. We include the two-shift argument. Its Gaussian
fluctuations dominate the bounded error in \eqref{weight}.
The square in \eqref{profile} arises from the larger of the two
normalized logarithms. No independence between $S_m$ and $H_2(m)$
is required.

\section{Zero counts in one cell}\label{geometry}
For $m\ge12$ put
\[
 F_m=H_2(m),\qquad Q_m=F_m-\pi^2/6,\qquad
 d_m=\sqrt{|S_m-1/2|/Q_m}.
\]
We will use $S_n\ge4$ for odd $n\ge7$, since the two adjacent
even integers have at least four divisors each. Thus for even
$m$ the terms $k=\pm1$ give $F_m\ge8$. For odd $m$ the terms
$k=\pm2,\pm4,\pm6$ give $F_m\ge8(1/4+1/16+1/36)>2.7$.
In particular $Q_m>1$ and $F_m+\pi^2/6<5Q_m$.

\begin{proposition}\label{cell}
In $|\re z-m|<1/2$ the function $\Phi$ has precisely two simple
real zeros if $S_m=0$ and none otherwise. In the same cell with
$0<|\im z|\le10^{-4}$ there is at most one conjugate pair, and
none if $S_m=0$. The vertical sides are zero-free up to this height.
If $S_m\ge1$ and $d_m\le10^{-3}$, the disk $|z-m|<2d_m$ contains
exactly one conjugate pair, with
\[
 |z_\pm-m\mp\ii d_m|\le120 d_m^2 .
\]
\end{proposition}

\begin{proof}
Write $z=m+w$, $w=t+\ii y$, $|t|\le1/2$. First take $y=0$.
For $S_m\ge2$ the central term alone gives $A(m+t)\ge8/\pi^2$.
If $S_m=1$, $m$ is even. The identity
$\sum_{k\in\Z}\sinc^2(t-k)=1$, obtained by differentiating the
partial fractions of the cotangent, gives
\[
 A(m+t)\ge1+\frac{\sin^2\pi t}{\pi^2}
 \left(8-\sum_{k\ne0}(t-k)^{-2}\right)\ge1.
\]
The sum is maximal at $|t|=1/2$ by pairing opposite $k$, and
there it is $\pi^2-4$.

If $S_m=0$, then $6\mid m$, $\tau(m)\ge6$ and
$S_{m\pm1}\ge6$. For $1/3\le|t|\le1/2$ the nearer neighbor
contributes at least $6(3/4)/(\pi^2(2/3)^2)>1$.
On $0<t\le1/3$ the logarithmic derivative of each nonzero
summand is
$2(\pi\cot\pi t+1/(k-t))\ge2(\pi/\sqrt3-1)>0$.
Reflection gives strict decrease on the opposite side, also with
nonzero derivative. This proves the real assertion.

Now let $0<y\le10^{-4}$. If $|t|\ge4y$, then for all $k$,
$\re((w-k)^{-2})\ge(240/289)(t-k)^{-2}$. Since
$|\sin\pi w|\ge|\sin\pi t|$, we obtain
\[
 \re\left(\frac{\pi^2\Phi(m+w)}{\sin^2\pi w}\right)
 \ge \frac{\pi^2}{\sin^2\pi t}
       \left(\frac{240}{289}A(m+t)-\frac12\right).
\]
This is positive when $S_m\ge1$ or $|t|\ge1/3$ by the preceding
bounds. For $S_m=0$, $4y\le t\le1/3$, write
$\theta=\arg\sin\pi w$. We have
\[
 y<\cot(\pi t)\tanh(\pi y)=\tan\theta\le y/t\le1/4 .
\]
For $k\le-1$ subtracting $\arctan(y/(t-k))$ from $\theta$ gives
an angle in $(0,\pi/2)$. For $k\ge1$ the same holds on adding
$\arctan(y/(k-t))$. These angles are the arguments of the sinc
terms modulo $\pi$. Each nonzero squared term has positive imaginary
part. For $t<0$ reflection and conjugation give negative imaginary
part. Hence every nonreal zero in the thin strip satisfies $|w|<5|y|$.

The cotangent identity also gives
\begin{equation}\label{model}
 \left(\frac{\pi w}{\sin\pi w}\right)^2\Phi(m+w)
 =S_m-\tfrac12+w^2R_m(w),\qquad
 R_m(w)=\sum_{k\ne0}\frac{S_{m+k}-1/2}{(w-k)^2}.
\end{equation}
We have $R_m(0)=Q_m$. For $|w|\le1/8$,
$|(1-w/k)^{-2}-1|\le3|w|$, whence
$|R_m(w)-Q_m|\le15|w| Q_m$. At a nonreal zero in the thin
strip this implies $|w|/2<d_m<6|y|\le10^{-3}$.
Whenever $d_m\le10^{-3}$, on $|w|=2d_m$ the quadratic part in
\eqref{model} has modulus at least $3d_m^2 Q_m$ and the error
is at most $120d_m^3Q_m$. Rouch\'e's theorem gives two zeros.
For $S_m=0$ the signs at $-2d_m,0,2d_m$ force both to be real.
Otherwise they are conjugate and nonreal by the real assertion.
The bound $|(w-\ii d_m)(w+\ii d_m)|\le120d_m^3$ at these zeros
gives the location since the larger factor has modulus at least
$d_m$. Every possible nonreal thin-strip zero was included in this disk.
\end{proof}
Summing Proposition~\ref{cell} over cells proves \eqref{identity}.

\begin{corollary}\label{safe}
For every integer $X\ge12$ put
\[
 Y_X=\min\{10^{-4},\,X^{-1/6}/10\}.
\]
In the closed rectangle $X-\tfrac12\le\re z\le 2X+\tfrac12$,
$|\im z|\le Y_X$ all zeros of $\Phi$ are real. In particular, for
$0<y\le Y_X$,
\[
 N_X(y)=\#\{m\in\cells:m-1\ \text{and}\ m+1\ \text{are prime}\}.
\]
For $12\le X\le10^{18}$ one can take $y=10^{-4}$.
\end{corollary}
\begin{proof}
We use $\tau(n)\le4n^{1/3}$ for $n\ge1$. To see this, maximize
$(b+1)p^{-b/3}$ over nonnegative integers $b$ for each prime $p$.
Successive ratios decrease. For $p=2,3,5,7$ the maximizing exponents
are $3,2,1,1$, respectively, and for $p\ge11$ the maximum is one.
The product of the maxima is $24/\sqrt[3]{315}<4$.

Put $U=\max(X,10^{18})$, so $Y_X=U^{-1/6}/10$.
Since $S_{m+k}\le8(2X+1+|k|)^{1/3}$, subadditivity gives
\[
 F_m\le16\big((2X+1)^{1/3}\zeta(2)+\zeta(5/3)\big)<36U^{1/3}.
\]
Here $(2X+1)^{1/3}<1.3U^{1/3}$, $\zeta(2)<5/3$ and
$\zeta(5/3)\le5/2$ by integral comparison for the last sum.
In particular $d_m\ge (2Q_m)^{-1/2}>U^{-1/6}/\sqrt{72}$.

Suppose there is a nonreal zero at height $h=|\im z|\le Y_X$.
The vertical sides are zero-free. By the proof of
Proposition~\ref{cell}, in its cell we have $S_m\ge1$,
$|z-m|<2d_m$ and $d_m<6h\le0.0006$. Hence the location estimate gives
\[
 h\ge (1-120d_m)d_m\ge0.928d_m
 > \frac{0.928}{\sqrt{72}}U^{-1/6}>Y_X,
\]
a contradiction. The real zero count gives the formula.
\end{proof}

\begin{example}
For $X=12$ the only prime-pair centres in $[12,24]$ are $12$ and $18$.
The strip at height $10^{-4}$ contains four zeros, two in each of
these cells, and $N_{12}(10^{-4})=2$. At $m=24$ the neighbours are
$23$ and $25$, giving $S_{24}=1$. This cell contains no zero in the strip.
\end{example}

\section{Small prime patterns in a dyadic interval}
We give a sieve estimate to compare one or two neighboring integers
with a product probability space. In the model, for each prime
$q$ in $(q_0,X^\eta]$, choose the residue of $m\bmod q$ uniformly
and independently across primes. Use $\Prob_*,\E_*$ for this model.
In both settings let
\[
 D_k=\prod_{\substack{q_0<q\le X^\eta\\q\mid m+k+1}}q .
\]
Dependence between two shifts at the same prime will be retained.

\begin{lemma}\label{sieve}
Let $q_0\ge 3$ and $0<\eps<1/4$. For sufficiently small fixed
$\eta>0$ depending only on $\eps$, any exact specification $\mathcal A$
of one or two of the products $D_k$, each at most $X^{1/10}$, satisfies
\[
 |\Prob(\mathcal A)-\Prob_*(\mathcal A)|
   \le\eps\Prob_*(\mathcal A)+O_\eps(X^{-9/10+o(1)}).
\]
The error is uniform in the shifts and in the specified products.
\end{lemma}
\begin{proof}
Incompatible specifications have probability zero in both spaces.
In the other cases the least common multiple $d$ of the specified
products is at most $X^{1/5}$. Its primes prescribe a single
class modulo $d$, and at each remaining prime $q$ we must avoid
$\nu_q\in\{1,2\}$ classes. The model probability is
$d^{-1}\prod_q(1-\nu_q/q)$ over these remaining primes.

Write $Y=X^\eta$ and partition them into groups
$Y^{2^{-j-1}}<q\le Y^{2^{-j}}$, $j\ge0$. There are $O(1+\log\log X)$
nonempty groups. By Mertens' estimate the sum of $\nu_q/q$ in a
group is bounded by an absolute constant $C$, and the probability
$V_j$ of avoiding the group in the model is bounded below by
an absolute constant. Let $U_j$ be the inclusion-exclusion polynomial
in the indicators of forbidden events through even degree
$b_j=2\lceil K(j+1)\rceil$, and let $L_j$ stop one term earlier.
For the true indicator $I_j$, Bonferroni's inequalities give
$L_j\le I_j\le U_j$. In particular $U_j\ge0$. A telescoping
product yields
\[
 \prod_j U_j-\sum_j(U_j-L_j)\prod_{i\ne j}U_i
 \ \le\ \prod_j I_j\ \le\ \prod_j U_j.
\]
In the model $\E_*(U_j-L_j)\le C^{b_j}/b_j!$. Choose $K$ large
enough that $\sum_j C^{b_j}/(b_j! V_j)<\eps/4$. Independence of
the groups shows both bounding expectations are within relative
error $\eps$ of $\prod V_j$, also after imposing the class modulo
$d$.

Every monomial in these two bounds uses a squarefree modulus $e$
coprime to $d$ with
$e\le X^{\eta\sum_j b_j2^{-j}}\le X^{1/10}$ on taking $\eta$
small enough. With the class modulo $d$ imposed, the monomial
corresponds to at most $2^{\omega(e)}$ classes modulo $de$,
where $\omega$ counts distinct prime factors. The discrepancy in
probability per class is at most $1/(X+1)$. Each $e$ occurs at most
once per product, with coefficient of absolute value one. Since
$2^{\omega(e)}\le\tau(e)\ll_\delta e^\delta$ for every $\delta>0$,
the total error is $O_\eps(X^{-9/10+o(1)})$. This proves the lemma.
\end{proof}

\section{The size of the weighted divisor sum}
\begin{proof}[Proof of Theorem~\ref{weighted}]
Put $\theta=1/a$ and $T=uL^{\kappa_a}$, where $u>0$ is fixed.

\smallskip
\noindent\textit{Upper bound.}
We have
\begin{equation}\label{moment}
 \sum_{n\le 7X}\tau(n)^\theta\ll_a X L^{\lambda-1}.
\end{equation}
Indeed $\tau^\theta=\ind*h$ in Dirichlet convolution with the
constant function, where $h$ is multiplicative with
$h(q^b)=(b+1)^\theta-b^\theta$ for $b\ge1$. This is nonnegative
and bounded by one. After summation the Euler product for the
majorant $7X\sum_{d\le7X}h(d)/d$ has local factors
$1+(\lambda-1)/q+O(q^{-2})$, giving \eqref{moment} by Mertens'
estimate.

The contribution from $|k|>4X$ to $H_a$ is
$O_a(X^{1+\delta-a})$ with $\delta=(a-1)/2$, hence less than
$T/2$ for large $X$. For $v\ge0$ we have
$\sum_{j\ge1}\min(1,v/j^a)\ll_a v^\theta$ by splitting at
$v^\theta$. Subadditivity of $v\mapsto\min(1,v)$ and a change of
variables $m+k=n$ therefore give
\begin{align*}
 \Prob(H_a>T)
 &\le\frac1{X+1}\sum_{m\in\cells}\sum_{1\le|k|\le4X}
      \min\left(1,\frac{2S_{m+k}}{T|k|^a}\right)\\
 &\ll_a\frac{T^{-\theta}}X\sum_{|n|\le6X}S_n^\theta
 \ll_a u^{-\theta}
\end{align*}
by \eqref{moment} and $\theta\kappa_a=\lambda-1$.

\smallskip
\noindent\textit{Large individual contributions.}
Fix a small $\eps>0$. Take $q_0$ sufficiently large, then
$\eta$ sufficiently small in Lemma~\ref{sieve}. The choices
below depend only on $\eps,a$. For $1\le k\le J=\lfloor L^3\rfloor$
define
\[
 U_k=\omega(D_k),\quad
 B_k=\{2^{U_k}>2Tk^a\},\quad b_k=\Prob_*(B_k),\qquad
 Z=\sum_{k=1}^J\ind_{B_k}\ind_{\{D_k\le X^{1/10}\}} .
\]
Each $B_k$ implies $S_{m+k}>Tk^a$ for large $X$, since
$\tau(m+k+1)\ge 2^{U_k}$ and $T\to\infty$.

In the product model the single-shift distribution of $(D_k,U_k)$
is common to all $k$. Denote a variable with this law by $(D,U)$.
Set $W=\lambda^U/(2T)^\theta$. Then
\begin{equation}\label{amplitude}
 A_*=\E_* W=(2T)^{-\theta}
 \prod_{q_0<q\le X^\eta}\left(1+\frac{\lambda-1}q\right)
 \asymp_{a,q_0,\eta} u^{-\theta}.
\end{equation}
The sequence $b_k=\Prob_*(W>k)$ is decreasing, with
$\sum_{k\le J} b_k\le A_*$. To estimate the loss from truncation,
change measure by the density $W/A_*$. Under the new measure the
indicators $q\mid D$ remain independent with probabilities
$\lambda/(q-1+\lambda)$. The mean of $U$ is
$\lambda\ell+O_{a,q_0,\eta}(1)$ and its variance is $O_a(\ell)$.
Consequently, in this measure,
\[
 \frac{\log W}{\ell}\ \longrightarrow\
 \lambda\log\lambda-\lambda+1\ \in(0,3)
\]
in probability. The ratio $\#\{1\le k\le J:k<W\}/W$ lies in
$[0,1]$ and tends to one in probability. Also the new mean of
$\log D$ is at most $2\eta L+O(1)$ by
$\sum_{q\le x}(\log q)/q=\log x+O(1)$ over primes.
Taking $20\eta<\eps$ and using Markov's inequality gives
\begin{equation}\label{mass}
 (1-\eps-o(1))A_*\le \E_* Z \le A_* .
\end{equation}

\smallskip
\noindent\textit{The second moment.}
Write $B_k=\{U_k\ge r_k\}$. For large $X$,
$1\le r_k\le C_1\ell$ with $C_1$ depending only on $a$.
Let $e_j$ be the elementary symmetric sum of degree $j$ in the
numbers $1/(q-1)$, $q_0<q\le X^\eta$. The model probability
of $U=j$ is $e_j\Prob_*(U=0)$. Counting a distinguished factor gives
\[
 \frac{e_j}{e_{j-1}}\ge
 \frac1j\left(\sum_{q_0<q\le X^\eta}\frac1{q-1}
                -\frac{j-1}{q_0}\right)
 \ge \frac1{2C_1}\qquad(1\le j\le C_1\ell)
\]
on choosing $q_0$ large enough. Hence lowering a threshold by
one multiplies its upper tail probability by at most $C_2=1+2C_1$.

For $k\ne l$, a prime $q\nmid k-l$ has disjoint success events
at the two shifts. Replacing their indicators by independent
Bernoulli variables of mean $1/q$ can only increase the joint
probability of the two thresholds. Indeed, with all other variables
fixed, the increment is $q^{-2}$ times the product of the two
nonnegative first differences of the threshold indicators.
At primes dividing $k-l$ the indicators coincide. Conditional
on $h$ successes at these common primes, the two remaining counts
after replacement are independent, each dominated by the full
single-shift count. Lowering the two thresholds by $h$ bounds
the conditional probability by $C_2^{2h}b_kb_l$. Averaging gives
\[
 \Prob_*(B_k\cap B_l)
 \le b_kb_l\prod_{\substack{q\mid k-l\\q>q_0}}(1+C_2^2/q).
\]
For any $d\ge1$, monotonicity gives
$\sum_{h\ge1,\,k+hd\le J} b_{k+hd}\le d^{-1}\sum_{k<l\le J} b_l$
by grouping consecutive blocks of length $d$. Expanding the
product over squarefree divisors of $k-l$, summing first over
$l>k$ and doubling, we obtain
\begin{equation}\label{pairs}
 \E_* Z(Z-1)
 \le A_*^2\prod_{q>q_0}(1+C_2^2/q^2)\le(1+\eps)A_*^2
\end{equation}
after increasing $q_0$.

\smallskip
\noindent\textit{Transfer to integers.}
The events defining the first two moments of $Z$ are disjoint
unions of exact specifications for each given shift or pair of shifts.
There are $O(J^2 X^{1/5})$ specifications in all. The sum of the
absolute remainder terms in Lemma~\ref{sieve} is $o(1)$. Thus
\eqref{mass} and \eqref{pairs} give
\[
 \E Z\ge (1-2\eps-o(1))A_*,
 \qquad
 \E Z^2\le (1+\eps)^2(A_*+A_*^2)+o(1).
\]
By Cauchy--Schwarz,
\[
 \Prob(H_a>T)\ge\Prob(Z>0)
 \ge \frac{(1-2\eps)^2}{(1+\eps)^2}\frac{A_*}{1+A_*}-o(1).
\]
For a fixed small $\eps$, \eqref{amplitude} gives the asserted
lower estimate for every fixed $u\ge1$, with the same constant.
For the lower tail in \eqref{weight}, first take $\eps$ arbitrarily
small, next fix $q_0,\eta$, and finally take $u>0$ sufficiently
small. The lower limit of the last probability can thus be made
arbitrarily close to one. The upper estimate completes the proof.
\end{proof}

\section{Two shifts and the limiting profile}

\begin{lemma}\label{normal}
For $m$ uniform on $\cells$, the two coordinates
\[
 \left(\frac{\log\tau(m+h)-(\log 2)\ell}{(\log2)\sqrt\ell}
       \right)_{h=-1,1}
\]
converge jointly in distribution to independent standard normal
variables.
\end{lemma}
\begin{proof}
Take $R=X^{1/\ell^2}$ and count only odd primes $q\le R$ in
$\omega(m+h)$. Compare the two counts with sums of independent
vectors indexed by these primes, each vector taking values
$(1,0),(0,1),(0,0)$ with probabilities $1/q,1/q,1-2/q$.
For every fixed total degree $r$, expansion of a mixed moment
gives discrepancy $O_r((2R)^r/X)$ by the Chinese remainder theorem.
A repeated prime either gives an identical condition or an
incompatible pair. Centering by the model means and dividing by
$\sqrt\ell$ leaves a discrepancy tending to zero in every fixed
moment, since $R^r=X^{o(1)}$.

The model means and variances are $\ell+O(\log\ell)$ by Mertens'
estimate, and the covariance is $-\sum_{2<q\le R}q^{-2}=O(1)$.
For every fixed real linear combination of the two centered counts,
each cumulant of order $r\ge3$ is $O_r(\ell)$, with the constant
also depending on the coefficients. Indeed the summands are
independent and every fixed positive raw moment of a summand is
$O_r(1/q)$. After normalization only the second cumulant survives.
The moment method and the Cram\'er--Wold theorem give the claimed
joint limit for the truncated counts.

The expected number of omitted prime factors per shift is
$O(1+\sum_{R<q\le3X}q^{-1})=O(\log\ell)$, using the interval
bound $1/q+1/(X+1)$ for divisibility. Finally
\[
 0\le\log\tau(n)-(\log2)\omega(n)
 \le(\log2)\sum_{\substack{q^b\mid n\\ b\ge2}}1
\]
with prime $q$. The latter sum has bounded expectation for
$n=m\pm1$ by summing $1/q^b+1/(X+1)$ over prime powers at most
$3X$. Both errors divided by $\sqrt\ell$ tend to zero in probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{transition}]
By Lemma~\ref{normal}, both shifted divisor counts tend to infinity
in probability, so $\Prob(S_m=0)\to0$. With probability tending
to one,
\[
 \log|S_m-1/2|=\max_{h=\pm1}\log\tau(m+h)+O(1).
\]
Theorem~\ref{weighted} at $a=2$ gives
$\log Q_m=2(\sqrt2-1)\ell+\op(1)$. Hence
\[
 \frac{\log d_m+\gamma\ell}{\frac12(\log2)\sqrt\ell}
 \ \xrightarrow{\ \mathrm{law}\ }\ \max(G_1,G_2)
\]
for independent standard normals $G_1,G_2$. In particular $d_m$
tends to zero in probability.

Outside a set of probability $o(1)$ we have $S_m\ge1$ and
$d_m<10^{-5}$. By Proposition~\ref{cell} the pair in this cell
has positive height $d_m(1+O(d_m))$, and no other nonreal pair
can occur below $10^{-4}$. For fixed $s$, $y_X(s)$ eventually
lies below that height bound. Replacing $\log d_m$ in the convergence
statement by the logarithm of the positive height on the good set
does not change the limit. Its distribution function is continuous
and equals $\Normal(s)^2$, proving \eqref{profile}. Comparing
$L^{-\alpha}$ with $y_X(s)$ for arbitrary fixed $s$ and then
taking $s$ to the appropriate infinity proves the power law.
\end{proof}

\begin{corollary}\label{quantiles}
For $X\ge12$ write
\[
 s_X(y)=\frac{\log y+\gamma\ell}{(\log 2)\sqrt\ell/2}.
\]
Then
\[
 \sup_{y>0}\left|\frac{B_X(y)}{X+1}-\Normal(s_X(y))^2\right|
 \longrightarrow 0 .
\]
For fixed $0<p<1$ let $h_X(p)$ be the infimum of the heights $y>0$
for which $B_X(y)\ge p(X+1)$. This infimum is finite and positive
for all sufficiently large $X$, and
\[
 \log h_X(p)=-\gamma\ell+
  \tfrac12(\log 2)\sqrt\ell\big(\Normal^{-1}(\sqrt p)+o(1)\big).
\]
\end{corollary}
\begin{proof}
The functions $s\mapsto B_X(y_X(s))/(X+1)$ are nondecreasing
and take values in $[0,1]$. Given $\eps>0$, choose a finite grid
on which successive values of $\Normal^2$ differ by at most $\eps$,
with the two end values within $\eps$ of zero and one, respectively.
Theorem~\ref{transition} gives convergence at the grid points.
Monotonicity bounds the error between them and on both tails by
$2\eps$ for large $X$. This proves uniform convergence since
$s_X$ is inverse to $y_X$. For $s_p=\Normal^{-1}(\sqrt p)$ the
fractions at $s_p-\eps$ and $s_p+\eps$ eventually straddle $p$
strictly. Their heights bound $h_X(p)$ and give the asserted formula.
\end{proof}

In particular, the critical height gives the lower quartile on the
normalized logarithmic scale. The median corresponds to
$\Normal^{-1}(1/\sqrt2)\simeq0.545$. The uniform estimate is for
absolute errors in proportions. It gives no relative error estimate
for a vanishing proportion or a count of prime pairs on its own.

\subsection*{Finite checks}
The script \texttt{anc/check.py} enumerates residue classes modulo
$5005$ for four shifts. It checks the joint patterns and threshold
bounds used in the finite model. The script \texttt{anc/check\_strip.py}
checks the constants in Corollary~\ref{safe}, the example and selected
values of the limiting profile. Both scripts use the Python standard
library. Their outputs accompany the source.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on divisor interpolation and its relation to twin-prime counts as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, the finite checks and the English manuscript. This included deriving an explicit strip containing only real zeros and the quantile formula. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}